\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The corank parity of a matroid has gamma-smooth threshold degree equal to its rank for all sufficiently small gamma > 0},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\dpm}{\deg_{\pm}}
\newcommand{\orth}{\operatorname{orth}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\rk}{\operatorname{rk}_{\pm}}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\COMP}{{\oplus}\mathrm{COMP}}
\newcommand{\ISO}{{\oplus}\mathrm{ISO}}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\AND}{\mathrm{AND}}
\newcommand{\up}{^{\uparrow}}
\newcommand{\inn}{\operatorname{in}}
\title{The corank parity of a matroid has $\gamma$-smooth threshold degree equal to its rank for all sufficiently small $\gamma>0$}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
The $\gamma$-smooth threshold degree of a Boolean function $f$, introduced by Sherstov and Wu, is the largest $d$ for which some probability distribution $\mu$ giving every input at least $\gamma$ times its uniform weight makes $(-1)^f\mu$ orthogonal to every polynomial of degree less than $d$; lower bounds on it give sign-rank lower bounds for composed functions. We prove that for every matroid of rank $R\ge1$ on $m$ elements, the parity of the corank of a subset has $\gamma$-smooth threshold degree exactly $R$ for every $0<\gamma\le\gamma_M$, where $\gamma_M\ge2^{-m}9^{-R}$ is explicit. For the complete graph this gives degree $n-1$ for the parity of the number of connected components, for every $0<\gamma\le2^{-n\log_2n-O(n)}$. The parity of the number of isolated vertices of an $n$-vertex graph has $\gamma$-smooth threshold degree exactly $\lceil n/2\rceil$ for every $n\ge4$ and every $0<\gamma\le2^{-n-O(\log^2n)}$. For the threshold degree itself ($\gamma=0$) these results give lower bounds only.
\end{abstract}

\section{Introduction}

Let $E$ be a finite set with $m$ elements. We identify the points of $\{0,1\}^E$ with the subsets $y\subseteq E$. For $\phi,\psi\colon\{0,1\}^E\to\R$ put $\langle\phi,\psi\rangle=\sum_{y}\phi(y)\psi(y)$ and $\|\phi\|_1=\sum_y|\phi(y)|$. Following Sherstov and Wu~\cite[Section~2.4]{SW19}, the \emph{orthogonal content} $\orth\phi$ is the least degree of a real polynomial $p$ in the coordinates of $y$ with $\langle\phi,p\rangle\ne0$ (and $\orth\phi=\infty$ if $\phi=0$). For a Boolean function $f\colon\{0,1\}^E\to\{0,1\}$ and a real number $0\le\gamma\le1$, the \emph{$\gamma$-smooth threshold degree} of $f$~\cite[equation~(2.5)]{SW19} is
\[
\dpm(f,\gamma)=\max_{\mu}\ \orth\big((-1)^f\mu\big),
\]
where the maximum is over the probability distributions $\mu$ on $\{0,1\}^E$ with $\mu(y)\ge\gamma2^{-m}$ for every $y$. It is nonincreasing in $\gamma$, and $\dpm(f,0)$ is the threshold degree $\dpm(f)$ of $f$, the least degree of a real polynomial $p$ with $\operatorname{sgn}p(y)=(-1)^{f(y)}$ for every $y$~\cite[Fact~2.7 and the remark after (2.5)]{SW19}. The parameter $\gamma$ matters because of a theorem that Sherstov and Wu attribute to Sherstov (Theorem~\ref{thm:sw} below): if $\dpm(f,\gamma)\ge d$, then the two-party function $f\circ\OR_\ell\circ\AND_2$ has sign-rank at least $\gamma\cdot\lfloor\ell/2\rfloor^{d/2}$, where the sign-rank of a two-party function is the least rank of a real matrix whose entries have the signs of the $\pm1$ matrix of the function. For $\gamma=0$ this bound is vacuous, so a lower bound on the threshold degree alone does not suffice. Sherstov and Wu used this route to construct, for every $\varepsilon>0$, constant-depth circuits in $n$ variables with sign-rank $\exp(\Omega(n^{1-\varepsilon}))$~\cite[abstract]{SW19}.

This note determines $\dpm(f,\gamma)$ for every $\gamma$ in an explicit interval $(0,\gamma_0]$ for three families of parity functions, by writing down dual polynomials.

\paragraph{Matroids.} A matroid $M$ on $E$ is given by its rank function $r\colon2^E\to\mathbb Z$, which satisfies $0\le r(A)\le|A|$, $r(A)\le r(B)$ for $A\subseteq B$, and $r(A\cup B)+r(A\cap B)\le r(A)+r(B)$~\cite[Section~2]{JVW90}. The rank of $M$ is $R=r(E)$; a set $A\subseteq E$ is \emph{spanning} if $r(A)=R$, and a \emph{basis} is a spanning set with $R$ elements. The \emph{corank} of $y\subseteq E$ is $R-r(y)$, and the \emph{corank parity} of $M$ is the Boolean function
\[
f_M(y)=(R-r(y))\bmod 2\qquad(y\subseteq E).
\]

\begin{theorem}\label{thm:main}
Let $M$ be a matroid of rank $R\ge1$ on a set $E$ of $m$ elements. Put
\[
Z=\sum_{u=0}^{R-1}\binom mu,\qquad L_M=2^{-m}\sum_{y\subseteq E}\ \Big|\sum_{\substack{D\subseteq E\setminus y\\ E\setminus D\ \mathrm{spanning}}}(-2)^{|D|}\Big|
\]
and
\[
\gamma_M=\max\Big\{\frac1{L_M},\ \frac1{1+Z(1+3^{2R-1})}\Big\}.
\]
Then $L_M\ge1$, $\gamma_M\ge2^{-m}9^{-R}$, and
\begin{enumerate}[(a)]
\item $\dpm(f_M,\gamma)\le R$ for every $0<\gamma\le1$;
\item $\dpm(f_M,\gamma)\ge R$ for every $0\le\gamma\le\gamma_M$.
\end{enumerate}
Hence $\dpm(f_M,\gamma)=R$ for every $0<\gamma\le\gamma_M$, and the threshold degree of $f_M$ is at least $R$.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:main} holds for every matroid of rank at least $1$ and gives the exact value $\dpm(f_M,\gamma)=R$ for every $\gamma$ in the interval $(0,\gamma_M]$; for $\gamma_M<\gamma\le1$ it gives only the upper bound $R$. The number $\gamma_M$ is a lower bound on the largest $\gamma$ with $\dpm(f_M,\gamma)=R$; it is not claimed to equal that largest value. The theorem does not determine the threshold degree $\dpm(f_M)=\dpm(f_M,0)$: part~(a) needs $\gamma>0$, and for $\gamma=0$ the theorem gives only $\dpm(f_M)\ge R$. The same scope applies to Theorems~\ref{thm:comp} and~\ref{thm:iso}.

In Theorem~\ref{thm:main}, $Z$ is the number of subsets of $E$ with fewer than $R$ elements, and $L_M=2^{-m}\|\Psi_M\|_1$ for one explicit function $\Psi_M$ (Proposition~\ref{prop:psi}). The two numbers in $\gamma_M$ come from two different \emph{dual polynomials}, that is, functions with the sign of $(-1)^{f_M}$ whose correlation with every polynomial of degree less than $R$ is zero (Section~\ref{sec:prelim}). The first, $1/L_M$, belongs to $\Psi_M$, which depends on $y$ only through its closure $\cl(y)$, the set of elements whose addition to $y$ does not raise the rank; up to scaling, $\Psi_M$ is the only function of orthogonal content at least $R$ with that property (Proposition~\ref{prop:psi}), and $L_M$ is bounded there in terms of the lattice of flats (the sets equal to their closure). For the binary projective geometry $PG(r-1,2)$, of rank $r$ on $2^r-1$ elements, this gives $1/L_M\ge2^{-\binom r2-3.17}$ (Corollary~\ref{cor:pg}), while the second number is at most $2^{-r^2+O(r\log r)}$. The second number is at least $2^{-m}9^{-R}$ for every matroid, so it is $2^{-O(R)}$ whenever $m=O(R)$.

\paragraph{Connected components.} For a graph $x$ on the vertex set $[n]=\{1,\dots,n\}$, regarded as a subset of the $N=\binom n2$ edges of the complete graph $K_n$, let $c(x)$ be the number of connected components of $x$ (isolated vertices count), and let $\COMP_n(x)=c(x)\bmod2$. The cycle matroid of $K_n$ gives a set $x$ of edges the rank $n-c(x)$ and has rank $n-1$, so its corank parity is $(c(x)-1)\bmod2=1-\COMP_n$, and Theorem~\ref{thm:main} applies, and $L_M$ can be evaluated.

\begin{theorem}\label{thm:comp}
For every integer $a\ge0$ let $e_a=2^{-\binom a2}\sum_{g}(-1)^{c(g)}$, the sum over all graphs $g$ on $[a]$ (so $e_0=1$ and $e_1=-1$), and let $F(z)=\sum_{a\ge0}e_az^a/a!$. For $n\ge2$ put $L_n=-n!\,[z^n]\log F(z)$. Then for every $n\ge2$:
\begin{enumerate}[(a)]
\item $\dpm(\COMP_n,\gamma)=n-1$ for every $0<\gamma\le1/L_n$, and $\dpm(\COMP_n,\gamma)\le n-1$ for every $0<\gamma\le1$;
\item $1\le L_n\le\frac12\,n!\,\big(\ln(1+1/e)\big)^{-n}<\frac12\,n!\cdot3.1923^n$, so that $\log_2L_n\le n\log_2n+0.232\,n+O(\log n)$.
\end{enumerate}
\end{theorem}

For example $L_2=1$ and $L_3=9/4$ (here $e_2=0$: on $[2]$ the empty graph has two components and the one-edge graph has one; the computation is at the end of Section~\ref{sec:comp}). The witness for (a) is $\Psi_M$ for the cycle matroid of $K_n$; by Proposition~\ref{prop:psi}(d), no dual polynomial of orthogonal content at least $n-1$ whose value at $x$ depends only on the vertex sets of the components of $x$ reaches a larger $\gamma$ (Question~\ref{q:comp}).

\paragraph{Isolated vertices.} Let $\iota(x)$ be the number of isolated vertices of the graph $x$ on $[n]$ and $\ISO_n(x)=\iota(x)\bmod2$. For $n\ge3$ this function is not the corank parity of a matroid on the edges of $K_n$ (adding one edge to the empty graph leaves $\iota\bmod2$ unchanged, so every edge would be a loop and $f_M$ would be constant), and its smooth threshold degree is $\lceil n/2\rceil$ in place of $n-1$.

\begin{theorem}\label{thm:iso}
For $n\ge4$ put
\[
A_n=\sum_{i=0}^n\binom ni2^{-\binom i2},\qquad W_n=1+\sum_{\substack{k\ge2\\ 2(n-k)>2^k}}\binom nk\Big(\frac32\Big)^{\binom k2},\qquad\gamma_n=\frac1{2^{n-1}(A_n+1)(W_n+n)}.
\]
Then for every $n\ge4$:
\begin{enumerate}[(a)]
\item $\dpm(\ISO_n,\gamma)=\lceil n/2\rceil$ for every $0<\gamma\le\gamma_n$, and $\dpm(\ISO_n,\gamma)\le\lceil n/2\rceil$ for every $0<\gamma\le1$;
\item $\log_2(1/\gamma_n)\le n+1.8(\log_2n)^2+O(\log n)$.
\end{enumerate}
\end{theorem}

In $\gamma_n$, $2^nA_n$ bounds $2^{-N}\|\Phi_n\|_1$ for the main dual polynomial $\Phi_n$ described below, and $W_n+n$ accounts for the graphs at which $\Phi_n$ is repaired: the empty graph, and the graphs whose number $k$ of non-isolated vertices satisfies $k\ge2$ and $2(n-k)>2^k$ (Lemma~\ref{lem:good}). Such $k$ have $2^k<2n$, so the sum in $W_n$ has fewer than $\log_2n$ terms; it is empty for $n=4$.

The proof is in Appendix~\ref{sec:iso}. The range $n\ge4$ cannot be extended: $\ISO_2$ is constant, and $\ISO_3(x)=1$ exactly when $x$ has at most one edge, so $(-1)^{\ISO_3(x)}=\operatorname{sgn}(x_1+x_2+x_3-3/2)$ and $\ISO_3$ has threshold degree $1<\lceil3/2\rceil$. The last step of the proof of Theorem~\ref{thm:iso} gives up a factor of nearly $2$ in $\gamma_n$ for a rounder formula.

\begin{corollary}\label{cor:sr}
Let $\ell\ge2$ be an integer, and for $f\colon\{0,1\}^E\to\{0,1\}$ let $f\circ\OR_\ell\circ\AND_2$ be the function of $(u,v)\in\{0,1\}^{E\times[\ell]}\times\{0,1\}^{E\times[\ell]}$ that applies $f$ to the set $\{e\in E:\ u_{e,j}=v_{e,j}=1\text{ for some }j\}$. Write $\rk$ for the sign-rank of the matrix $[(-1)^{g(u,v)}]_{u,v}$ of a two-party function $g$.
\begin{enumerate}[(a)]
\item For every matroid $M$ of rank $R\ge1$ on $m$ elements and every $\ell$ with $\lfloor\ell/2\rfloor\ge324\cdot4^{m/R}$, $\rk(f_M\circ\OR_\ell\circ\AND_2)\ge2^R$.
\item For every $n\ge4$ and every $\ell\ge512$, $\rk(\ISO_n\circ\OR_\ell\circ\AND_2)\ge2^{n+1}/((A_n+1)(W_n+n))=2^{n-O(\log^2n)}$.
\end{enumerate}
\end{corollary}

In (a), if $m\le cR$ for a constant $c$, the constant $\ell=648\cdot4^c$ already gives sign-rank at least $2^R$. In (b) with $\ell=512$ each party holds $L=512\binom n2$ bits, so $n=\Theta(\sqrt L)$ and the bound is $2^{\Omega(\sqrt L)}$; as a function of the input length this is weaker than the sign-rank $\exp(\Omega(n^{1-\varepsilon}))$ of the $n$-variable constant-depth circuits of~\cite{SW19}. Corollary~\ref{cor:sr} illustrates the route; it is not a competitive sign-rank bound. Sign-rank $2^{\Omega(L)}$ for an explicit two-party function with $L$ bits per party (inner product modulo $2$) follows from Forster's theorem~\cite{For02} (as recalled in~\cite[Section~1.2]{SW19}), and the interest of the route is for functions in $\mathrm{AC}^0$. Neither $\COMP_n$ nor $\ISO_n$ is in $\mathrm{AC}^0$ (as a family in $n$), so the corank parities of the cycle matroids of complete graphs are not either; the corank parity of some other matroids is in $\mathrm{AC}^0$ (for the uniform matroid of rank $1$ on $m$ elements it is the NOR of the $m$ variables). The parity of $k$ bits $b_1,\dots,b_k$ is a projection of $\COMP_{2k}$ (put the pair $\{2i-1,2i\}$ in the graph exactly when $b_i=0$, so that $c=k+\sum_ib_i$) and of $\ISO_{k+2}$ (join vertex $i\le k$ to vertex $k+1$ exactly when $b_i=0$, and add the edge $\{k+1,k+2\}$, so that $\iota=\sum_ib_i$), and parity is not in $\mathrm{AC}^0$. Part~(a) for the cycle matroid of $K_n$ needs $\lfloor\ell/2\rfloor\ge324\cdot2^n$, as $m/R=n/2$; it is useful when $m=O(R)$.

\paragraph{Idea of the proofs.} The upper bounds are a certificate argument: a basis, a spanning tree or an edge cover forces the value of the function, and the indicator of the corresponding subcube is a polynomial of that degree which every positive distribution correlates with $(-1)^f$ (Lemma~\ref{lem:cert}).

For the lower bounds we write down dual polynomials, which certify $\dpm(f,\gamma)\ge d$ (Lemma~\ref{lem:dual}). For the lower bound of Theorem~\ref{thm:main} we use $\lambda_t(y)=(-1)^{|y|}\sum_D(-t)^{|D|}$, the sum over the sets $D\subseteq E\setminus y$ whose complement is spanning. Its sum over the supersets of a set $S$ vanishes unless $S$ is spanning, which gives orthogonal content $R$; and $(-1)^{R-r(y)}\lambda_t(y)$ is, up to a sign that does not depend on $y$ and a positive factor, the generating polynomial of the spanning sets of the contraction $M/y$ at $-1/t$, a value $T_{M/y}(1,1-1/t)$ of the Tutte polynomial, which is positive for $t>1$ by deletion and contraction. At $t=2$ this is $\Psi_M$. The second number in $\gamma_M$ comes from $(-1)^{f_M}$ itself: its moments of order less than $R$ are canceled by a correction supported on sets with fewer than $R$ elements, and the sign is repaired at those sets by copies of $\lambda_1$ for restrictions of $M$.

For Theorem~\ref{thm:iso} the function $\Phi_n(x)=\sum_{J\subseteq\Iso(x)}(-1)^{|J|}2^{e(J)}$, where $e(J)$ is the number of edges of $K_n$ that meet $J$, has superset sums $2^{N-|S|}$ at the edge sets $S$ that cover all vertices and $0$ elsewhere, hence orthogonal content $\lceil n/2\rceil$; it has the right sign except possibly at graphs with fewer than $\log_2(2n)$ non-isolated vertices, and at those graphs it is repaired by products of one small factor per connected component.

\paragraph{Credit and priority.} The $\gamma$-smooth threshold degree and Theorem~\ref{thm:sw} are from Sherstov and Wu~\cite[equation~(2.5), Theorem~2.18]{SW19}, who attribute the latter to Sherstov and state that it is implicit in~\cite{Sh11,RS10}. The correction of low-order moments on a Hamming ball (Lemma~\ref{lem:ball}) is a variant of a lemma of Razborov and Sherstov~\cite{RS10}, in the form of~\cite[Lemma~3.1]{SW19}. The Tutte polynomial and its definition through the rank generating function are classical~\cite[equations~(2.1), (2.2)]{JVW90}. The M\"obius functions of the lattice of partitions and of the lattice of subspaces of $\F_2^r$ (Proposition~\ref{prop:comp}, Appendix~\ref{app:pg}) are classical~\cite[Chapter~3]{Sta12}, as are the exponential formula behind Lemma~\ref{lem:cumulant} and the tree function of Lemma~\ref{lem:tree}~\cite[Chapter~5]{Sta99}; we include short proofs to keep the note self-contained. To our knowledge, Theorems~\ref{thm:main}, \ref{thm:comp} and~\ref{thm:iso} have not been stated before.

\section{Preliminaries}\label{sec:prelim}

\subsection{Dual polynomials}

For $S\subseteq E$ let $\chi_S(y)=\prod_{e\in S}y_e$, which is $1$ if $S\subseteq y$ and $0$ otherwise, and for $\phi\colon\{0,1\}^E\to\R$ let
\[
\phi\up(S)=\langle\phi,\chi_S\rangle=\sum_{y\supseteq S}\phi(y)
\]
be its \emph{superset sums}. On $\{0,1\}^E$ every polynomial of degree less than $d$ agrees with a linear combination of the $\chi_S$ with $|S|<d$ (as $y_e^2=y_e$), so
\begin{equation}\label{eq:orth}
\orth\phi\ge d\iff\phi\up(S)=0\text{ for every }S\subseteq E\text{ with }|S|<d.
\end{equation}
A function is determined by its superset sums, since $\phi(y)=\sum_{S\supseteq y}(-1)^{|S\setminus y|}\phi\up(S)$.

Throughout, $f\colon\{0,1\}^E\to\{0,1\}$ and $s=(-1)^f$. A nonzero function $\psi\colon\{0,1\}^E\to\R$ with $s(y)\psi(y)\ge0$ for every $y$ is called a \emph{dual polynomial} for $f$ (Sherstov and Wu~\cite[Fact~2.6]{SW19} also require $\orth\psi\ge d$ in this name; we state the orthogonal content separately each time). For $\psi$ with $s(y)\psi(y)>0$ for every $y$ put
\[
\gamma(\psi)=2^m\,\frac{\min_y|\psi(y)|}{\|\psi\|_1}\in(0,1].
\]

\begin{lemma}\label{lem:dual}
Let $d\ge0$ be an integer and let $\psi\colon\{0,1\}^E\to\R$ satisfy $s(y)\psi(y)>0$ for every $y$ and $\orth\psi\ge d$. Then $\dpm(f,\gamma)\ge d$ for every $0\le\gamma\le\gamma(\psi)$.
\end{lemma}
\begin{proof}
$\mu=|\psi|/\|\psi\|_1$ is a probability distribution with $\mu(y)\ge\gamma(\psi)2^{-m}\ge\gamma2^{-m}$ for every $y$, and $(-1)^f\mu=\psi/\|\psi\|_1$ has orthogonal content at least $d$.
\end{proof}

\begin{lemma}[certificates]\label{lem:cert}
Let $Q\subseteq\{0,1\}^E$ be a subcube obtained by fixing the values of $k$ coordinates, and suppose that $f$ is constant on $Q$. Then $\dpm(f,\gamma)\le k$ for every $0<\gamma\le1$.
\end{lemma}
\begin{proof}
The indicator $1_Q$ is a product of $k$ factors $y_e$ or $1-y_e$, a polynomial of degree $k$. Let $\mu$ be a probability distribution with $\mu\ge\gamma2^{-m}>0$ everywhere and let $b$ be the value of $f$ on $Q$. Then $\langle(-1)^f\mu,1_Q\rangle=(-1)^b\mu(Q)\ne0$, so $\orth((-1)^f\mu)\le k$. This holds for every admissible $\mu$, so the maximum defining $\dpm(f,\gamma)$ is at most $k$.
\end{proof}

The next lemma cancels the low-order moments of a sign function by a correction supported on small sets; it is a variant of~\cite[Lemma~3.1]{SW19}.

\begin{lemma}[ball correction]\label{lem:ball}
Let $s\colon\{0,1\}^E\to\{-1,1\}$ and let $d\ge1$ be an integer. Put $Z_d=\sum_{u=0}^{d-1}\binom mu$. There is $\zeta\colon\{0,1\}^E\to\R$ with $\zeta(y)=0$ whenever $|y|\ge d$, $\orth(s+\zeta)\ge d$ and $\|\zeta\|_1\le2^mZ_d$.
\end{lemma}
\begin{proof}
For $|T|<d$ put $\zeta(T)=-\sum_{U\supseteq T,\ |U|<d}(-1)^{|U\setminus T|}s\up(U)$. For $|S|<d$,
\[
\zeta\up(S)=-\sum_{U\supseteq S,\ |U|<d}s\up(U)\sum_{S\subseteq T\subseteq U}(-1)^{|U\setminus T|}=-s\up(S),
\]
because the inner sum is $1$ if $U=S$ and $0$ otherwise. So $(s+\zeta)\up(S)=0$ for $|S|<d$, and $\orth(s+\zeta)\ge d$ by~\eqref{eq:orth}. Since $|s\up(U)|\le2^{m-|U|}$ and a set $U$ has $2^{|U|}$ subsets $T$, $\|\zeta\|_1\le\sum_{|U|<d}2^{|U|}2^{m-|U|}=2^mZ_d$.
\end{proof}

\begin{lemma}[ball scheme]\label{lem:scheme}
Let $d\ge1$ be an integer, $\kappa\ge0$ a real number and $Z_d=\sum_{u=0}^{d-1}\binom mu$. Suppose that for every $x\subseteq E$ with $|x|<d$ there is $\lambda_x\colon\{0,1\}^E\to\R$ with
\begin{enumerate}[(i)]
\item $s(y)\lambda_x(y)\ge0$ for every $y$,
\item $\orth\lambda_x\ge d$,
\item $\lambda_x(x)\ne0$ and $\|\lambda_x\|_1\le\kappa\,|\lambda_x(x)|$.
\end{enumerate}
Then there is $\psi$ with $s(y)\psi(y)\ge1$ for every $y$, $\orth\psi\ge d$ and $\|\psi\|_1\le2^m(1+Z_d(1+\kappa))$. Consequently $\dpm(f,\gamma)\ge d$ for every $0\le\gamma\le1/(1+Z_d(1+\kappa))$.
\end{lemma}
\begin{proof}
Take $\zeta$ from Lemma~\ref{lem:ball} and put $\psi=s+\zeta+\sum_{|x|<d}c_x\lambda_x$ with $c_x=\max(0,-s(x)\zeta(x))/|\lambda_x(x)|$. By (ii), $\orth\psi\ge d$. By (i), every term $c_x s\lambda_x$ is nonnegative, and $s(x)\lambda_x(x)=|\lambda_x(x)|$. If $|y|\ge d$ then $\zeta(y)=0$ and $s(y)\psi(y)\ge1$. If $|y|<d$ then $s(y)\psi(y)\ge1+s(y)\zeta(y)+c_y|\lambda_y(y)|\ge1$. As $s\psi>0$,
\begin{align*}
\|\psi\|_1=\sum_ys(y)\psi(y)&\le2^m+\|\zeta\|_1+\sum_{|x|<d}c_x\|\lambda_x\|_1\\
&\le2^m+\|\zeta\|_1+\kappa\sum_{|x|<d}|\zeta(x)|\le2^m(1+Z_d(1+\kappa)).
\end{align*}
The last claim is Lemma~\ref{lem:dual}, since $\gamma(\psi)\ge2^m/\|\psi\|_1$.
\end{proof}

\begin{theorem}[{Sherstov and Wu~\cite[Theorem~2.18]{SW19}}]\label{thm:sw}
Let $f\colon\{0,1\}^n\to\{0,1\}$ be given. Suppose that $\dpm(f,\gamma)\ge d$, where $\gamma$ and $d$ are positive reals. Fix an integer $\ell\ge2$ and define $F\colon\{0,1\}^{\ell n}\times\{0,1\}^{\ell n}\to\{0,1\}$ by $F=f\circ\OR_\ell\circ\AND_2$. Then $\rk(F)\ge\gamma\cdot\lfloor\ell/2\rfloor^{d/2}$.
\end{theorem}

\subsection{Matroids and spanning sets}

Let $M$ be a matroid on $E$ with rank function $r$. For $H\subseteq E$ the \emph{restriction} $M|H$ is the matroid on $H$ with rank function $r$ restricted to the subsets of $H$, and $M\setminus e=M|(E\setminus\{e\})$. For $y\subseteq E$ the \emph{contraction} $M/y$ is the matroid on $E\setminus y$ with rank function $J\mapsto r(J\cup y)-r(y)$; it has rank $R-r(y)$, and $J\subseteq E\setminus y$ is spanning in $M/y$ exactly when $J\cup y$ is spanning in $M$. (Restrictions and contractions of matroids are matroids~\cite[Section~2]{JVW90}.) An element $e$ is a \emph{loop} if $r(\{e\})=0$; then $r(A\cup\{e\})=r(A)$ for every $A$. The \emph{closure} of $A\subseteq E$ is $\cl(A)=\{e\in E:\ r(A\cup\{e\})=r(A)\}$; it satisfies $A\subseteq\cl(A)$, $r(\cl(A))=r(A)$ and $\cl(A)\subseteq\cl(B)$ for $A\subseteq B$. A \emph{flat} is a set $G$ with $\cl(G)=G$; every closure is a flat, $E$ is a flat, and $A$ is spanning exactly when $\cl(A)=E$. For example, in the cycle matroid of $K_3$ (Section~\ref{sec:comp}; $m=3$, $R=2$, and every set of at most two edges has rank equal to its number of edges) the flats are $\emptyset$, the three single edges and $E$; the spanning sets are the sets of at least two edges; and the contraction by one edge is the matroid on the other two edges in which each edge alone is spanning.

For a matroid $N$ on a set $A$, of rank $\rho$, define the polynomial
\[
P_N(u)=\sum_{J\subseteq A\ \mathrm{spanning\ in}\ N}u^{|J|-\rho}.
\]
In terms of the Tutte polynomial $T_N$ of $N$~\cite[equations~(2.1), (2.2)]{JVW90}, $P_N(u)=T_N(1,1+u)$; we use only the following.

\begin{lemma}\label{lem:dc}
For every matroid $N$, $P_N(u)>0$ for every real $u>-1$, and $P_N(-1)\ge0$.
\end{lemma}
\begin{proof}
Induction on the size of the ground set $A$ of $N$. If $A=\emptyset$ then $P_N=1$. Otherwise fix $e\in A$ and let $\rho$ be the rank of $N$. If $e$ is a loop, then $N\setminus e$ has rank $\rho$ and a set $J\subseteq A\setminus\{e\}$ is spanning in $N\setminus e$ exactly when $J$, and exactly when $J\cup\{e\}$, is spanning in $N$; so each such $J$ contributes $u^{|J|-\rho}+u^{|J|+1-\rho}=(1+u)u^{|J|-\rho}$, and $P_N(u)=(1+u)P_{N\setminus e}(u)$. If $e$ is not a loop, then $N/e$ has rank $\rho-1$, and the spanning sets of $N$ that contain $e$ are the sets $J'\cup\{e\}$ with $J'$ spanning in $N/e$; they contribute $\sum_{J'}u^{|J'|+1-\rho}=P_{N/e}(u)$. The spanning sets of $N$ that avoid $e$ are the spanning sets of $N\setminus e$ if $N\setminus e$ has rank $\rho$, and there are none otherwise; they contribute $P_{N\setminus e}(u)$ or $0$. So $P_N(u)=P_{N/e}(u)+\delta P_{N\setminus e}(u)$ with $\delta\in\{0,1\}$. In both cases the claim for $N$ follows from the claim for $N\setminus e$ and $N/e$.
\end{proof}

\section{Matroids: proof of Theorem~\ref{thm:main}}\label{sec:matroid}

Throughout this section $M$ is a matroid on $E$, $|E|=m$, with rank function $r$ and rank $R$, and $s(y)=(-1)^{R-r(y)}=(-1)^{f_M(y)}$.

The functions $\lambda_t$ of the next theorem are the building blocks of both dual polynomials in Theorem~\ref{thm:main}: $\Psi_M$ is $\lambda_2$ up to sign, and the local witnesses of Lemma~\ref{lem:matlocal} are $\lambda_1$ for restrictions of $M$.

\begin{theorem}\label{thm:lambda}
For a real number $t$ define $\lambda_t\colon\{0,1\}^E\to\R$ by
\[
\lambda_t(y)=(-1)^{|y|}\sum_{\substack{D\subseteq E\setminus y\\ E\setminus D\ \mathrm{spanning}}}(-t)^{|D|}\qquad(y\subseteq E),
\]
with $(-t)^0=1$ also for $t=0$. Then:
\begin{enumerate}[(a)]
\item $\lambda_t\up(S)=(-1)^{|S|}(-t)^{m-|S|}$ if $S$ is spanning, and $\lambda_t\up(S)=0$ otherwise. Hence $\orth\lambda_t\ge R$, and $\orth\lambda_t=R$ if $t\ne0$.
\item For $t\ne0$ and every $y\subseteq E$,
\[
s(y)\lambda_t(y)=(-1)^m\,t^{\,m-|y|-R+r(y)}\,P_{M/y}(-1/t).
\]
\item For $t>1$, $(-1)^ms(y)\lambda_t(y)>0$ for every $y$; for $t=1$, $(-1)^ms(y)\lambda_1(y)\ge0$ for every $y$.
\item $\lambda_t(E)=(-1)^m$, and $|\lambda_t(y)|\le(1+|t|)^{m-|y|}$ for every $y$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Exchanging the sums,
\[
\lambda_t\up(S)=\sum_{\substack{D\cap S=\emptyset\\ E\setminus D\ \mathrm{spanning}}}(-t)^{|D|}\sum_{S\subseteq y\subseteq E\setminus D}(-1)^{|y|},
\]
and the inner sum is $(-1)^{|S|}$ if $E\setminus D=S$ and $0$ otherwise. So only $D=E\setminus S$ can contribute, and it does exactly when $S$ is spanning. A spanning set has at least $R$ elements, so $\orth\lambda_t\ge R$ by~\eqref{eq:orth}; for a basis $B$ and $t\ne0$, $\langle\lambda_t,\chi_B\rangle=\pm t^{m-R}\ne0$, so $\orth\lambda_t\le R$.

(b) Put $A=E\setminus y$ and $\rho=R-r(y)$, the rank of $M/y$. For $D\subseteq A$ let $J=A\setminus D$; then $E\setminus D=y\cup J$ is spanning in $M$ exactly when $J$ is spanning in $M/y$. Hence
\[
\lambda_t(y)=(-1)^{|y|}(-t)^{|A|}\sum_{J\ \mathrm{spanning\ in}\ M/y}(-1/t)^{|J|}=(-1)^{|y|}(-t)^{|A|}(-1/t)^{\rho}P_{M/y}(-1/t),
\]
and $(-1)^{|y|+|A|+\rho}=(-1)^ms(y)$.

(c) For $t\ge1$ we have $-1/t\ge-1$, with strict inequality for $t>1$; apply Lemma~\ref{lem:dc} to (b).

(d) For $y=E$ only $D=\emptyset$ occurs. In general $|\lambda_t(y)|\le\sum_{D\subseteq E\setminus y}|t|^{|D|}=(1+|t|)^{m-|y|}$.
\end{proof}

For $t=0$ the function $\lambda_0(y)=(-1)^{|y|}$ is the parity character, of orthogonal content $m$.

The lattice of flats of $M$, ordered by inclusion, has largest element $E$. Let $\nu$ be the function on flats determined by
\begin{equation}\label{eq:mobius}
\sum_{\text{flats }G\supseteq F}\nu(G)=\begin{cases}1&\text{if }F=E,\\0&\text{otherwise,}\end{cases}\qquad\text{for every flat }F
\end{equation}
($\nu(G)$ is the value $\mu(G,E)$ of the M\"obius function of the lattice of flats; we write $\nu$ to keep $\mu$ for distributions. The system is triangular with respect to inclusion, so it has exactly one solution.)

\begin{proposition}\label{prop:psi}
Let $\Psi_M=(-1)^m\lambda_2$. Then:
\begin{enumerate}[(a)]
\item $\Psi_M\up(S)=2^{m-|S|}$ if $S$ is spanning and $\Psi_M\up(S)=0$ otherwise; in particular $\orth\Psi_M\ge R$.
\item $s(y)\Psi_M(y)$ is a positive integer for every $y$, and $s(E)\Psi_M(E)=1$. Hence $\gamma(\Psi_M)=1/L_M$ with $L_M=2^{-m}\|\Psi_M\|_1$, the number defined in Theorem~\ref{thm:main}, and $L_M\ge1$.
\item For every $y\subseteq E$,
\[
\Psi_M(y)=2^m\sum_{\text{flats }G\supseteq\cl(y)}\nu(G)\,2^{-|G|},
\]
so $\Psi_M(y)$ depends only on $\cl(y)$, and
\[
L_M\le\sum_{\text{flats }G}|\nu(G)|\,\beta(G),\qquad\beta(G)=\sum_{\text{flats }F\subseteq G}2^{|F|-|G|}.
\]
\item If $\psi\colon\{0,1\}^E\to\R$ has $\orth\psi\ge R$ and $\psi(y)$ depends only on $\cl(y)$, then $\psi=C\,\Psi_M$ for a constant $C$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) is Theorem~\ref{thm:lambda}(a) at $t=2$, since $(-1)^m(-1)^{|S|}(-2)^{m-|S|}=2^{m-|S|}$.

(b) By Theorem~\ref{thm:lambda}(b),(c) at $t=2$, $s(y)\Psi_M(y)=2^{m-|y|-R+r(y)}P_{M/y}(-1/2)>0$. It is an integer because $\lambda_2$ is integer valued, and it is $1$ at $y=E$ by Theorem~\ref{thm:lambda}(d). So $\min_y|\Psi_M(y)|=1$ and $\gamma(\Psi_M)=2^m/\|\Psi_M\|_1$; and $\|\Psi_M\|_1\ge2^m$.

(c) Let $\Psi'(y)$ be the right-hand side. For a flat $G$ and a set $y$ we have $\cl(y)\subseteq G$ exactly when $y\subseteq G$. So, for every $S\subseteq E$, counting the sets $y$ with $S\subseteq y\subseteq G$,
\[
(\Psi')\up(S)=2^m\sum_{\text{flats }G\supseteq S}\nu(G)\,2^{-|G|}\,2^{|G|-|S|}=2^{m-|S|}\sum_{\text{flats }G\supseteq\cl(S)}\nu(G),
\]
which by~\eqref{eq:mobius} is $2^{m-|S|}$ if $\cl(S)=E$, that is, if $S$ is spanning, and $0$ otherwise. By (a), $\Psi'$ and $\Psi_M$ have the same superset sums, so $\Psi'=\Psi_M$. For the bound, a flat $F$ is the closure of at most $2^{|F|}$ sets $y$ (all of them subsets of $F$), so
\[
L_M=2^{-m}\sum_y|\Psi_M(y)|\le\sum_{\text{flats }F}2^{|F|}\sum_{\text{flats }G\supseteq F}|\nu(G)|\,2^{-|G|}=\sum_{\text{flats }G}|\nu(G)|\,\beta(G).
\]

(d) The idea: $\psi\up$ vanishes at small sets whose closures are all the flats other than $E$, and this forces the system~\eqref{eq:mobius} up to a factor.

\emph{Step 1: $\psi$ in terms of flats.} Write $\psi(y)=w(\cl(y))$. There is a function $v$ on flats with $w(F)=\sum_{\text{flats }G\supseteq F}v(G)$ for every flat $F$ (again a triangular system). Then $\psi(y)=\sum_Gv(G)[y\subseteq G]$ and, as in (c), with $u(G)=v(G)2^{|G|}$,
\[
\psi\up(S)=2^{-|S|}\sum_{\text{flats }G\supseteq\cl(S)}u(G)\qquad\text{for every }S\subseteq E.
\]

\emph{Step 2: small sets spanning the flats.} Every flat $F\ne E$ has $r(F)\le R-1$ (a flat of rank $R$ is spanning, so its closure, which is itself, is $E$) and is the closure of a set $S\subseteq F$ with $|S|=r(F)<R$: take a maximal subset $S$ of $F$ with $r(S)=|S|$; then $r(S\cup\{e\})=r(S)$ for every $e\in F$ by maximality, so $F\subseteq\cl(S)\subseteq\cl(F)=F$ and $|S|=r(S)=r(F)$. For this $S$, $\psi\up(S)=0$ by~\eqref{eq:orth}, so by Step 1, $\sum_{G\supseteq F}u(G)=0$ for every flat $F\ne E$.

\emph{Step 3: uniqueness.} The function $G\mapsto u(E)\nu(G)$ satisfies the same equations and has the same value $u(E)$ at $G=E$; the system~\eqref{eq:mobius} is triangular, so $u(G)=u(E)\nu(G)$ for every flat $G$. With (c),
\[
\psi(y)=\sum_{\text{flats }G\supseteq\cl(y)}u(G)2^{-|G|}=u(E)\sum_{\text{flats }G\supseteq\cl(y)}\nu(G)2^{-|G|}=u(E)2^{-m}\Psi_M(y).
\]
\end{proof}

For example, for the cycle matroid of $K_3$ ($m=3$, $R=2$), $f_M(y)=1$ exactly when $|y|=1$; the values of $\nu$ at the flats $\emptyset$, a single edge and $E$ are $2$, $-1$ and $1$; and $\Psi_M$ takes the values $5$, $-3$, $1$, $1$ at the sets of $0$, $1$, $2$, $3$ edges. Its sum is $5-9+3+1=0$, its superset sum at a single edge is $-3+1+1+1=0$, its superset sum at two edges is $1+1=2$, and $L_M=(5+9+3+1)/8=9/4$.

\begin{lemma}[local witnesses]\label{lem:matlocal}
Let $x\subseteq E$. There is $\lambda_x\colon\{0,1\}^E\to\R$ with $s(y)\lambda_x(y)\ge0$ for every $y$, $\orth\lambda_x\ge R$, $|\lambda_x(x)|=1$ and $\|\lambda_x\|_1\le3^{|x|+R-r(x)}$.
\end{lemma}
\begin{proof}
Choose $B'\subseteq E\setminus x$ with $|B'|=R-r(x)$ and $r(x\cup B')=R$ (add elements that raise the rank, one at a time), and put $H=x\cup B'$, $h=|H|=|x|+R-r(x)$. The restriction $M|H$ has rank $R$, and $r$ is its rank function, so its corank parity is $f_M$ restricted to the subsets of $H$. Let $\lambda_1^{H}$ be the function of Theorem~\ref{thm:lambda} for $M|H$ and $t=1$, and put $\lambda_x(y)=(-1)^h\lambda_1^H(y)$ for $y\subseteq H$ and $\lambda_x(y)=0$ otherwise. By Theorem~\ref{thm:lambda}(c), $s\lambda_x\ge0$. For $S\subseteq E$, $\lambda_x\up(S)=0$ if $S\not\subseteq H$, and otherwise $\lambda_x\up(S)=(-1)^h(\lambda_1^H)\up(S)$, which by Theorem~\ref{thm:lambda}(a) vanishes unless $r(S)=R$, hence unless $|S|\ge R$; so $\orth\lambda_x\ge R$. At $y=x$ the sum defining $\lambda_1^H(x)$ runs over the sets $D\subseteq B'$ with $r(x\cup(B'\setminus D))=R$; since $r(x\cup(B'\setminus D))\le r(x)+|B'|-|D|=R-|D|$, only $D=\emptyset$ occurs, and $|\lambda_x(x)|=1$. Finally $|\lambda_x(y)|\le2^{h-|y|}$ by Theorem~\ref{thm:lambda}(d), and $\sum_{y\subseteq H}2^{h-|y|}=3^h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(a) Let $B$ be a basis. Every $y\supseteq B$ has $r(y)=R$, so $f_M=0$ on the subcube $\{y:\ y\supseteq B\}$, which fixes $R$ coordinates; apply Lemma~\ref{lem:cert}.

(b) By Proposition~\ref{prop:psi}(a),(b) and Lemma~\ref{lem:dual}, $\dpm(f_M,\gamma)\ge R$ for $0\le\gamma\le1/L_M$, and $L_M\ge1$. For the second number apply Lemma~\ref{lem:scheme} with $d=R\ge1$ and the functions of Lemma~\ref{lem:matlocal}: for $|x|<R$ we have $|x|+R-r(x)\le2R-1$ (as $|x|\le R-1$ and $r(x)\ge0$), so $\kappa=3^{2R-1}$ is admissible and $\dpm(f_M,\gamma)\ge R$ for $0\le\gamma\le1/(1+Z(1+3^{2R-1}))$.

Finally $Z\le2^m-1$ (the term $u=m$ is missing, as $R-1<m$), so $1+Z(1+3^{2R-1})\le2^m(1+3^{2R-1})\le2^m9^R$ (as $1+9^R/3\le9^R$), which gives $\gamma_M\ge2^{-m}9^{-R}$. The last sentence of the theorem follows from (a), (b) and the monotonicity of $\dpm(f,\gamma)$ in $\gamma$.
\end{proof}

\begin{corollary}\label{cor:pg}
Let $r\ge1$ and let $M=PG(r-1,2)$ be the matroid on the $m=2^r-1$ nonzero vectors of $\F_2^r$ in which the rank of a set is the dimension of its linear span. Then $L_M\le8.95\cdot2^{\binom r2}$, so $\dpm(f_M,\gamma)=r$ for every $0<\gamma\le2^{-\binom r2-3.17}$.
\end{corollary}

The proof is in Appendix~\ref{app:pg}. For large $r$ the second number in $\gamma_M$ is much smaller for this matroid: $Z\ge\binom{m}{r-1}\ge(m/r)^{r-1}$ gives $1/(1+Z(1+3^{2r-1}))\le2^{-r^2+O(r\log r)}$.

\section{Connected components: proof of Theorem~\ref{thm:comp}}\label{sec:comp}

Let $n\ge2$, $E=E(K_n)$ and $N=\binom n2$. The cycle matroid $M(K_n)$~\cite[Section~2]{JVW90} is the matroid on $E$ whose independent sets are the forests; its rank function is $r(x)=n-c(x)$, the number of edges of a maximal forest in $x$. Its rank is $R=n-1$, the spanning sets are the connected graphs on $[n]$, and $f_{M(K_n)}=1-\COMP_n$. Since $(-1)^{1-f}\mu=-(-1)^f\mu$, the functions $f$ and $1-f$ have the same $\gamma$-smooth threshold degree for every $\gamma$. For a graph $x$ let $\sigma(x)$ be the partition of $[n]$ into the vertex sets of its components. For a partition $\pi$ of $[n]$ let $|\pi|$ be its number of blocks, $E_\pi$ the set of pairs of vertices that lie in one block, and $\inn(\pi)=|E_\pi|=\sum_{B\in\pi}\binom{|B|}2$. We write $\pi\ge\sigma$ if every block of $\sigma$ lies in a block of $\pi$. A pair $uv$ lies in the closure of $x$ exactly when $u$ and $v$ are in one component of $x$; so the closure of $x$ in $M(K_n)$ is $E_{\sigma(x)}$, the flats are the sets $E_\pi$, and $E_\pi\supseteq\cl(x)$ exactly when $\pi\ge\sigma(x)$.

\begin{lemma}\label{lem:cumulant}
For every sequence of reals $g_1,g_2,\dots$ and every $k\ge1$, with $G(z)=\sum_{a\ge1}g_az^a/a!$,
\[
\sum_{\pi}(-1)^{|\pi|-1}(|\pi|-1)!\prod_{B\in\pi}g_{|B|}=k!\,[z^k]\log(1+G(z)),
\]
the sum over all partitions $\pi$ of $[k]$.
\end{lemma}
\begin{proof}
For $j\ge1$, $k!\,[z^k]G(z)^j$ is the sum of $\prod_{i}g_{|B_i|}$ over the ordered $j$-tuples $(B_1,\dots,B_j)$ of pairwise disjoint nonempty sets with union $[k]$, that is, $j!$ times the sum over the partitions with $j$ blocks. Now use $\log(1+G)=\sum_{j\ge1}(-1)^{j-1}G^j/j$.
\end{proof}

\begin{proposition}\label{prop:comp}
Let $M=M(K_n)$ with $n\ge2$. Then $\nu(E_\pi)=(-1)^{|\pi|-1}(|\pi|-1)!$ for every partition $\pi$ of $[n]$,
\[
\Psi_M(x)=2^N\sum_{\pi\ge\sigma(x)}(-1)^{|\pi|-1}(|\pi|-1)!\,2^{-\inn(\pi)},
\]
and $L_M=L_n$, the number defined in Theorem~\ref{thm:comp}.
\end{proposition}
\begin{proof}
The partitions $\pi\ge\sigma$ correspond to the partitions of the set of the $k=|\sigma|$ blocks of $\sigma$, with the same number of blocks. Lemma~\ref{lem:cumulant} with $g_a=1$ for all $a$ gives $\sum_{\pi\ge\sigma}(-1)^{|\pi|-1}(|\pi|-1)!=k!\,[z^k]\log e^z$, which is $1$ if $k=1$ and $0$ if $k\ge2$. This is the system~\eqref{eq:mobius}, which proves the formula for $\nu$; the formula for $\Psi_M$ is then Proposition~\ref{prop:psi}(c).

Write $\nu_\pi=(-1)^{|\pi|-1}(|\pi|-1)!$. By Proposition~\ref{prop:psi}(b), $2^NL_M=\sum_xs(x)\Psi_M(x)$ with $s(x)=(-1)^{c(x)-1}$, so
\[
-2^NL_M=\sum_x(-1)^{c(x)}\Psi_M(x)=2^N\sum_\pi\nu_\pi2^{-\inn(\pi)}\sum_{x\subseteq E_\pi}(-1)^{c(x)}.
\]
A graph $x\subseteq E_\pi$ is a disjoint union of graphs $x_B$ on the blocks $B$ of $\pi$, and $c(x)=\sum_Bc(x_B)$; hence $\sum_{x\subseteq E_\pi}(-1)^{c(x)}=\prod_{B\in\pi}2^{\binom{|B|}2}e_{|B|}=2^{\inn(\pi)}\prod_Be_{|B|}$. Therefore $L_M=-\sum_\pi\nu_\pi\prod_{B\in\pi}e_{|B|}$, and Lemma~\ref{lem:cumulant} with $g_a=e_a$ gives $L_M=-n!\,[z^n]\log F(z)$.
\end{proof}

\begin{proposition}\label{prop:lbound}
For every $n\ge1$, with the sum over all partitions $\sigma$ of $[n]$ and $\varrho=\ln(1+1/e)$,
\[
L_{M(K_n)}\le\sum_{\sigma}|\sigma|^{|\sigma|-2}\le\frac{n!}{2\varrho^n}.
\]
\end{proposition}

The proof is in Appendix~\ref{app:comp}.

\begin{proof}[Proof of Theorem~\ref{thm:comp}]
(a) By Theorem~\ref{thm:main} for $M(K_n)$, whose rank $n-1$ is at least $1$, and by Proposition~\ref{prop:comp}, $\dpm(\COMP_n,\gamma)=\dpm(f_{M(K_n)},\gamma)$ is at most $n-1$ for every $0<\gamma\le1$ and equal to $n-1$ for $0<\gamma\le1/L_n$.

(b) $L_n\ge1$ by Proposition~\ref{prop:psi}(b), and $L_n\le n!/(2\varrho^n)$ by Propositions~\ref{prop:comp} and~\ref{prop:lbound}. Numerically $1/\varrho=3.19221\ldots<3.1923$. Since $\log_2n!=n\log_2n-n\log_2e+O(\log n)$ and $\log_2(1/\varrho)-\log_2e=0.2318\ldots<0.232$, $\log_2L_n\le n\log_2n+0.232\,n+O(\log n)$.
\end{proof}

The values $L_2=1$ and $L_3=9/4$: here $e_1=-1$, $e_2=0$ and $e_3=-1/4$, so $F(z)=1-z-z^3/24+\cdots$ and $\log F(z)=-z-z^2/2-3z^3/8-\cdots$.

\section{Sign-rank and open questions}\label{sec:sr}

\begin{proof}[Proof of Corollary~\ref{cor:sr}]
The function $f\circ\OR_\ell\circ\AND_2$ of the corollary is the function $F$ of Theorem~\ref{thm:sw}, with the coordinates of $f$ indexed by $E$.

(a) By Theorem~\ref{thm:main}, $\dpm(f_M,\gamma)\ge R$ with $\gamma=2^{-m}9^{-R}$. As $\lfloor\ell/2\rfloor^{R/2}\ge(18\cdot2^{m/R})^R=18^R2^m$, Theorem~\ref{thm:sw} gives $\rk\ge2^{-m}9^{-R}\cdot18^R2^m=2^R$.

(b) By Theorem~\ref{thm:iso}, $\dpm(\ISO_n,\gamma_n)\ge\lceil n/2\rceil$. As $\lfloor\ell/2\rfloor\ge2^8$, $\lfloor\ell/2\rfloor^{\lceil n/2\rceil/2}\ge2^{2n}$, and Theorem~\ref{thm:sw} gives $\rk\ge2^{2n}\gamma_n=2^{n+1}/((A_n+1)(W_n+n))$, which is $2^{n-O(\log^2n)}$ by Theorem~\ref{thm:iso}(b).
\end{proof}

\begin{question}\label{q:comp}
Is there a constant $C$ such that $\dpm(\COMP_n,2^{-Cn})=n-1$ for every $n\ge2$? Theorem~\ref{thm:comp} gives $\gamma=1/L_n$, where we know only $\log_2L_n\le n\log_2n+0.232\,n+O(\log n)$; by Proposition~\ref{prop:psi}(d) a dual polynomial with a larger $\gamma$ cannot depend on the graph only through the vertex sets of its components.
\end{question}

\begin{question}
What is the largest $\gamma$ with $\dpm(\ISO_n,\gamma)=\lceil n/2\rceil$? Theorem~\ref{thm:iso} gives $\gamma\ge2^{-n-O(\log^2n)}$, and we know no upper bound below $1$ that holds for every $n\ge4$.
\end{question}

\begin{question}
What are the threshold degrees $\dpm(f_M)$, $\dpm(\COMP_n)$ and $\dpm(\ISO_n)$? The theorems of this note give the lower bounds $R$, $n-1$ and $\lceil n/2\rceil$, and no upper bound below the number of variables.
\end{question}

\appendix

\section{The norm bound for complete graphs}\label{app:comp}

This appendix proves Proposition~\ref{prop:lbound}. A \emph{multigraph} here has a finite vertex set and finitely many edges, each joining two distinct vertices; several edges may join the same two vertices. For a multigraph $Q$ on $c\ge1$ vertices and a real $u$ let
\[
C_Q(u)=\sum_{J}u^{|J|-(c-1)},
\]
the sum over the sets $J$ of edges of $Q$ such that $J$ connects all $c$ vertices. Let $\tau(Q)$ be the number of spanning trees of the simple graph underlying $Q$ (two vertices adjacent when at least one edge of $Q$ joins them).

\begin{lemma}\label{lem:multi}
For every multigraph $Q$ on $c\ge1$ vertices and every $-1<u<0$, $0\le C_Q(u)\le(-u)^{-(c-1)}\tau(Q)$.
\end{lemma}
\begin{proof}
Induction on the number of edges. If $Q$ has no edge, both $C_Q(u)$ and $\tau(Q)$ are $1$ if $c=1$ and $0$ if $c\ge2$. Otherwise let $i,j$ be two vertices joined by $p\ge1$ edges $g_1,\dots,g_p$. Let $Q'$ be $Q$ without these $p$ edges, and let $Q''$ be obtained from $Q'$ by identifying $i$ and $j$; $Q''$ is a multigraph on $c-1$ vertices (no edge of $Q'$ joins $i$ and $j$, so no edge of $Q''$ joins a vertex to itself). A set $J$ that contains none of the $g$'s connects all vertices of $Q$ exactly when it does so in $Q'$. A set $J$ that contains exactly $q\ge1$ of the $g$'s connects all vertices of $Q$ exactly when the rest of $J$ connects all vertices of $Q''$, and then $|J|-(c-1)=(|J|-q)-(c-2)+(q-1)$. Hence
\[
C_Q(u)=C_{Q'}(u)+\Big(\sum_{q=1}^p\binom pqu^{q-1}\Big)C_{Q''}(u)=C_{Q'}(u)+\big(1+w+\dots+w^{p-1}\big)C_{Q''}(u),\qquad w=1+u,
\]
because $\sum_{q\ge1}\binom pqu^{q-1}=((1+u)^p-1)/u$. As $0<w<1$, $0<1+w+\dots+w^{p-1}<1/(1-w)=1/(-u)$. By induction $C_Q(u)\ge0$ and
\[
C_Q(u)\le(-u)^{-(c-1)}\tau(Q')+(-u)^{-1}(-u)^{-(c-2)}\tau(Q'')=(-u)^{-(c-1)}\big(\tau(Q')+\tau(Q'')\big).
\]
The spanning trees of the simple graph underlying $Q$ that do not use the edge $ij$ are the spanning trees counted by $\tau(Q')$. Those that use $ij$ correspond, by contracting $ij$, to the spanning trees of the multigraph obtained from that simple graph by contracting $ij$; every spanning tree of the simple graph underlying $Q''$ is the image of at least one of them. So $\tau(Q')+\tau(Q'')\le\tau(Q)$.
\end{proof}

\begin{lemma}\label{lem:psibound}
Let $M=M(K_n)$, let $x$ be a graph on $[n]$, $\sigma=\sigma(x)$ and $c=|\sigma|$. Then $|\Psi_M(x)|\le2^{N-\inn(\sigma)}c^{\,c-2}$.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:lambda}(b) at $t=2$, $|\Psi_M(x)|=2^{N-|x|-(c-1)}P_{M/x}(-1/2)$. A set $J\subseteq E\setminus x$ is spanning in $M/x$ exactly when $x\cup J$ is connected. The $\inn(\sigma)-|x|$ pairs of $E\setminus x$ inside the blocks of $\sigma$ are loops of $M/x$, and each loop contributes the factor $1+u$ to $P_{M/x}(u)$ (proof of Lemma~\ref{lem:dc}). For a set $J$ of pairs between different blocks, $x\cup J$ is connected exactly when $J$ connects all vertices of the multigraph $Q_\sigma$ whose vertices are the blocks of $\sigma$ and whose edges are the pairs between different blocks, each joining the two blocks of its endpoints. So $P_{M/x}(u)=(1+u)^{\inn(\sigma)-|x|}C_{Q_\sigma}(u)$, and by Lemma~\ref{lem:multi} at $u=-1/2$ and Cayley's formula $\tau(Q_\sigma)\le c^{\,c-2}$,
\[
|\Psi_M(x)|\le2^{N-|x|-(c-1)}\,2^{-(\inn(\sigma)-|x|)}\,2^{c-1}c^{\,c-2}=2^{N-\inn(\sigma)}c^{\,c-2}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:tree}
Let $U(w)=\sum_{c\ge1}c^{\,c-2}w^c/c!$. The series converges for $0\le w\le1/e$, and $U(1/e)\le\frac12$.
\end{lemma}
\begin{proof}
Let $\vartheta(w)=\sum_{c\ge1}c^{\,c-1}w^c/c!$. By the Lagrange inversion formula, $\vartheta$ is the formal power series solution of $\vartheta=we^{\vartheta}$. Termwise, $wU'(w)=\vartheta(w)$. Differentiating $\vartheta=we^\vartheta$ gives $\vartheta'=e^\vartheta+\vartheta\vartheta'$, so $(\vartheta-\vartheta^2/2)'=\vartheta'(1-\vartheta)=e^\vartheta=\vartheta/w=U'$; as both series have constant term $0$, $U=\vartheta-\vartheta^2/2$ as formal power series. Since $c!\ge(c/e)^c$, the coefficients of $\vartheta$ and $U$ are at most $e^c/c$ and $e^c/c^2$, so both series converge for $|w|<1/e$, where the identity $U=\vartheta-\vartheta^2/2$ holds between their sums, and the series $U(1/e)$ converges. For real $0\le w<1/e$, $U(w)=\vartheta(w)-\vartheta(w)^2/2\le\frac12$, because $\theta-\theta^2/2\le\frac12$ for every real $\theta$. The coefficients of $U$ are nonnegative, so $U(1/e)=\lim_{w\to1/e}U(w)\le\frac12$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lbound}]
At most $2^{\inn(\sigma)}$ graphs $x$ have $\sigma(x)=\sigma$, since they are subsets of $E_\sigma$. By Lemma~\ref{lem:psibound},
\[
2^NL_{M(K_n)}=\sum_x|\Psi_M(x)|\le\sum_\sigma2^{\inn(\sigma)}2^{N-\inn(\sigma)}|\sigma|^{|\sigma|-2}=2^N\sum_\sigma|\sigma|^{|\sigma|-2}.
\]
The number of partitions of $[n]$ into $c$ blocks is $n!\,[z^n](e^z-1)^c/c!$, so $\sum_\sigma|\sigma|^{|\sigma|-2}=n!\,[z^n]\,U(e^z-1)$. The power series $U(e^z-1)$ in $z$ has nonnegative coefficients, and at $z=\varrho=\ln(1+1/e)$ its sum is $U(1/e)\le\frac12$ by Lemma~\ref{lem:tree}. Hence $[z^n]U(e^z-1)\le\varrho^{-n}U(1/e)\le1/(2\varrho^n)$.
\end{proof}

\section{The binary projective geometry: proof of Corollary~\ref{cor:pg}}\label{app:pg}

Let $\binom ij_2$ be the number of $j$-dimensional subspaces of $\F_2^i$. We use the $q$-binomial theorem at $q=2$: $\sum_{j=0}^k\binom kj_22^{\binom j2}X^j=\prod_{i=0}^{k-1}(1+2^iX)$.

The flats of $M=PG(r-1,2)$ are the sets $V\setminus\{0\}$ for the subspaces $V$ of $\F_2^r$; a flat of dimension $i$ has $2^i-1$ elements. The flats that contain the flat $V\setminus\{0\}$ of a subspace $V$ of dimension $r-k$ correspond to the subspaces of $\F_2^r/V\cong\F_2^k$. At $X=-1$ the $q$-binomial theorem gives $\sum_{j=0}^k\binom kj_2(-1)^j2^{\binom j2}=0$ for $k\ge1$, and the sum is $1$ for $k=0$; since the flats of dimension $r-j$ that contain $V\setminus\{0\}$ number $\binom kj_2$, this is the system~\eqref{eq:mobius}, and so $\nu(G)=(-1)^j2^{\binom j2}$ for a flat $G$ of dimension $r-j$. For a flat $G$ of dimension $i$, $\beta(G)=\beta_i:=\sum_{l=0}^i\binom il_22^{2^l-2^i}$.

We claim $\beta_i\le15/8$ for every $i\ge0$. Directly, $\beta_0=1$, $\beta_1=3/2$, $\beta_2=15/8$, $\beta_3=199/128$ and $\beta_4=34999/32768$. Let $i\ge5$. Since $\binom il_2=\prod_{a=0}^{l-1}\frac{2^{i-a}-1}{2^{l-a}-1}\le2^{l(i-l)}\prod_{b\ge1}(1-2^{-b})^{-1}$ and $\prod_{b\ge1}(1-2^{-b})\ge\frac12\cdot\frac34\cdot\big(1-\sum_{b\ge3}2^{-b}\big)=\frac9{32}>\frac14$, we have $\binom il_2\le4\cdot2^{i^2/4}$. For $l<i$, $2^l-2^i\le-2^{i-1}$. So $\beta_i\le1+i\cdot2^{2+i^2/4-2^{i-1}}$; the last term is $20\cdot2^{-39/4}<0.03$ at $i=5$ and decreases in $i$ for $i\ge5$. This proves the claim.

By Proposition~\ref{prop:psi}(c), the claim, and the $q$-binomial theorem at $X=1$,
\[
L_M\le\sum_{j=0}^r\binom rj_22^{\binom j2}\beta_{r-j}\le\frac{15}8\prod_{i=0}^{r-1}(1+2^i)=\frac{15}8\,2^{\binom r2}\prod_{i=0}^{r-1}(1+2^{-i}).
\]
Finally $\prod_{i\ge0}(1+2^{-i})\le2\cdot\frac32\cdot\frac54\cdot\frac98\cdot\frac{17}{16}\cdot\exp\big(\sum_{i\ge5}2^{-i}\big)=4.4824\ldots\cdot e^{1/16}<4.772$, and $\frac{15}8\cdot4.772<8.95<2^{3.17}$. The statement about $\dpm$ is Theorem~\ref{thm:main}, since $\gamma_M\ge1/L_M\ge2^{-\binom r2-3.17}$.

\section{Isolated vertices: proof of Theorem~\ref{thm:iso}}\label{sec:iso}

In this appendix $n\ge2$, graphs have vertex set $[n]$, $E=E(K_n)$, $N=\binom n2$, and for a graph $x\subseteq E$: $\Iso(x)$ is its set of isolated vertices, $\iota(x)=|\Iso(x)|$, $k(x)=n-\iota(x)$ is the number of non-isolated vertices (a graph never has exactly one non-isolated vertex, so $k(x)\ne1$), $|x|$ is the number of edges, and $s(x)=(-1)^{\iota(x)}$. For $J\subseteq[n]$ let $e(J)=N-\binom{n-|J|}2$ be the number of edges of $K_n$ with an endpoint in $J$. Define
\[
\Phi_n(x)=\sum_{J\subseteq\Iso(x)}(-1)^{|J|}\,2^{e(J)}.
\]

\begin{lemma}\label{lem:cover}
For every edge set $S\subseteq E$, $\Phi_n\up(S)=2^{N-|S|}$ if every vertex is an endpoint of an edge of $S$, and $\Phi_n\up(S)=0$ otherwise. Hence $\orth\Phi_n\ge\lceil n/2\rceil$.
\end{lemma}
\begin{proof}
Let $V(S)$ be the set of endpoints of the edges of $S$. Exchanging the sums, $\Phi_n\up(S)=\sum_{J\subseteq[n]}(-1)^{|J|}2^{e(J)}\cdot\#\{x\supseteq S:\ J\subseteq\Iso(x)\}$. If $J$ meets $V(S)$ the number is $0$. Otherwise the $e(J)$ edges that meet $J$ are not in $S$, and $x$ must contain $S$ and avoid these edges, so the number is $2^{N-|S|-e(J)}$. Hence $\Phi_n\up(S)=2^{N-|S|}\sum_{J\subseteq[n]\setminus V(S)}(-1)^{|J|}$, which is $2^{N-|S|}$ if $V(S)=[n]$ and $0$ otherwise. A set of fewer than $\lceil n/2\rceil$ edges has at most $2\lceil n/2\rceil-2<n$ endpoints; apply~\eqref{eq:orth}.
\end{proof}

Call a graph $x$ \emph{good} if $2\iota(x)\le2^{k(x)}$ and \emph{bad} otherwise. Recall $A_n=\sum_{i=0}^n\binom ni2^{-\binom i2}$.

\begin{lemma}\label{lem:good}
Let $x$ be a graph with $k=k(x)$ and $\iota=\iota(x)$.
\begin{enumerate}[(a)]
\item $s(x)\Phi_n(x)=2^{N-\binom k2}\sum_{j=0}^{\iota}(-1)^ja_j$ with $a_j=\binom{\iota}j2^{-kj-\binom j2}$, and $|\Phi_n(x)|\le2^{N-\binom k2}A_n$.
\item If $x$ is good, then $1\le s(x)\Phi_n(x)\le2^{N-\binom k2}$.
\item If $x$ is bad, then either $x$ is the empty graph or $2\le k\le\lfloor n/2\rfloor$ and $2^k<2n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In the definition of $\Phi_n(x)$ put $j=\iota-|J|$. Then $n-|J|=k+j$ and $\binom{k+j}2=\binom k2+kj+\binom j2$, so $(-1)^{\iota}(-1)^{|J|}2^{e(J)}=(-1)^j2^{N-\binom k2}2^{-kj-\binom j2}$, and there are $\binom{\iota}j$ sets $J$ for each $j$. The bound follows from $a_j\le\binom nj2^{-\binom j2}$.

(b) Here $a_0=1$ and $a_{j+1}/a_j=\frac{\iota-j}{j+1}2^{-k-j}\le\iota2^{-k}\le\frac12$, so the alternating sum lies between $a_0-a_1\ge\frac12$ and $a_0=1$. This gives the upper bound and $s(x)\Phi_n(x)\ge2^{N-\binom k2-1}$. If $k=n$ then $\iota=0$ and $s(x)\Phi_n(x)=1$. If $k<n$ then $\iota\ge1$, so $2^k\ge2$ and $k\ge2$ (as $k\ne1$), and $N-\binom k2\ge N-\binom{n-1}2=n-1\ge1$; so $s(x)\Phi_n(x)\ge1$.

(c) If $k=0$ then $x$ is empty. Otherwise $k\ge2$ and $2(n-k)>2^k$, so $2^k<2n$. If $k\ge\lfloor n/2\rfloor+1$ then $2(n-k)\le2\lceil n/2\rceil-2<2(\lfloor n/2\rfloor+1)\le2^{\lfloor n/2\rfloor+1}\le2^k$, and $x$ would be good.
\end{proof}

The local repairs are products over the connected components. For a graph $x$ with an edge we fix one component $C_h$ of $x$ that has an edge and give every other component $C$ a set $b(C)$ of at most $|E(C)|+1$ pairs, its \emph{block}, whose presence decides how many isolated vertices $C$ has. On the graphs that agree with $x$ outside the blocks, $(-1)^{\iota}$ is a product of one sign per block, and $\lambda_x$ is a product of one factor per block, each with sum $0$; this gives orthogonal content at least the number of blocks. For example, for $n=5$ and $x=\{12,34\}$ the components are $\{1,2\}$, $\{3,4\}$ and $\{5\}$; with $C_h=\{1,2\}$ and $h=1$ the blocks are $b(\{3,4\})=\{34,31\}$ and $b(\{5\})=\{51\}$, and $\lambda_x$ has orthogonal content at least $2$.

\begin{lemma}[product witnesses]\label{lem:local}
Let $x$ be a graph on $[n]$ with at least one edge and with $c(x)$ connected components. There is $\lambda_x\colon\{0,1\}^E\to\R$ with
\begin{enumerate}[(i)]
\item $s(y)\lambda_x(y)\ge0$ for every $y$,
\item $\orth\lambda_x\ge c(x)-1$,
\item $\lambda_x(x)\ne0$ and $\|\lambda_x\|_1\le2^{\,n+|x|-2}\,|\lambda_x(x)|$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a component $C_h$ of $x$ that has an edge and a vertex $h\in C_h$. To every other component $C$ assign a \emph{block} $b(C)\subseteq E$:
\begin{enumerate}[(1)]
\item if $C=\{v\}$, then $b(C)=\{vh\}$;
\item if $C=\{l,w\}$, then $b(C)=\{lw,\,lh\}$;
\item if $|C|\ge3$, fix a spanning tree of $C$ and a leaf $l$ of it; $b(C)$ consists of the edges of $x$ at $l$ and the pair $lh$.
\end{enumerate}
Every pair in $b(C)$ has one endpoint in $C$ and the other in $C\cup\{h\}$, so the blocks are pairwise disjoint and contain no edge of $C_h$. Let $Q_x$ be the set of graphs $y$ that agree with $x$ outside the blocks. For $y\in Q_x$ we determine the isolated vertices. The vertices of $C_h$ keep their edges inside $C_h$, so none is isolated. Let $C\ne C_h$. Every pair at a vertex of $C$ that is not in $b(C)$ lies in no block, and is an edge of $y$ exactly when it is an edge of $x$. If $C=\{v\}$: $v$ is isolated in $y$ exactly when $vh\notin y$. If $C=\{l,w\}$: $w$ is isolated exactly when $lw\notin y$, and $l$ exactly when $lw,lh\notin y$. If $|C|\ge3$: the spanning tree minus $l$ is a tree on $C\setminus\{l\}$, which has at least two vertices, so every vertex of $C\setminus\{l\}$ has an edge of $x$ that is not at $l$, hence in no block, and is never isolated; and $l$ is isolated exactly when no pair of $b(C)$ is in $y$. Hence, writing $y_C=y\cap b(C)$,
\[
\iota(y)=\sum_{C\ne C_h}\iota_C(y_C)\qquad(y\in Q_x),
\]
where $\iota_C(y_C)$ is the number of isolated vertices of $y$ in $C$. Let $\epsilon_C(y_C)=(-1)^{\iota_C(y_C)}$, so that $s(y)=\prod_C\epsilon_C(y_C)$ on $Q_x$. Each $\epsilon_C$ takes both values on the subsets of $b(C)$: for $C=\{v\}$ it is $-1$ at $\emptyset$ and $+1$ at $\{vh\}$; for $C=\{l,w\}$ it is $-1$ at $\{lh\}$ and $+1$ at the three other subsets; for $|C|\ge3$ it is $-1$ at $\emptyset$ and $+1$ at the other $2^{|b(C)|}-1$ subsets. Define
\[
\theta_C(z)=\frac{\epsilon_C(z)}{2\cdot\#\{z'\subseteq b(C):\ \epsilon_C(z')=\epsilon_C(z)\}}\qquad(z\subseteq b(C)),
\]
so that $\sum_z\theta_C(z)=0$ and $\sum_z|\theta_C(z)|=1$, and put $\lambda_x(y)=\prod_{C\ne C_h}\theta_C(y_C)$ for $y\in Q_x$ and $\lambda_x(y)=0$ for $y\notin Q_x$.

(i) On $Q_x$, $s(y)\lambda_x(y)=\prod_C\epsilon_C(y_C)\theta_C(y_C)>0$.

(ii) Let $S\subseteq E$ with $|S|<c(x)-1$, the number of blocks. If $S$ contains a pair outside the blocks that is not an edge of $x$, then no $y\in Q_x$ contains $S$ and $\lambda_x\up(S)=0$. Otherwise $\lambda_x\up(S)=\prod_C\sum_{z\supseteq S\cap b(C)}\theta_C(z)$, and some block has $S\cap b(C)=\emptyset$, whose factor is $\sum_z\theta_C(z)=0$. By~\eqref{eq:orth}, $\orth\lambda_x\ge c(x)-1$.

(iii) $\|\lambda_x\|_1=1$ and $1/|\lambda_x(x)|=\prod_C2\cdot\#\{z':\epsilon_C(z')=\epsilon_C(x_C)\}$. For $C=\{v\}$ the factor is $2$. For $C=\{l,w\}$, $x_C=\{lw\}$ and the factor is $6\le2^{|E(C)|+2}$, where $E(C)$ is the set of edges of $x$ inside $C$. For $|C|\ge3$, $x_C\ne\emptyset$ and the factor is $2(2^{|b(C)|}-1)<2^{|b(C)|+1}\le2^{|E(C)|+2}$, since $b(C)$ has at most $|E(C)|$ edges of $x$ and one more pair. Let $q$ be the number of components with at least two vertices, so $2q\le k(x)$. Then
\[
\frac{\|\lambda_x\|_1}{|\lambda_x(x)|}\le2^{\iota(x)}\prod_{C\ne C_h,\ |C|\ge2}2^{|E(C)|+2}\le2^{\iota(x)+|x|+2(q-1)}\le2^{\iota(x)+|x|+k(x)-2}=2^{n+|x|-2}.\qedhere
\]
\end{proof}

\begin{lemma}[the empty graph]\label{lem:star}
Let $n\ge3$. There is $\lambda_\emptyset\colon\{0,1\}^E\to\R$ with $s\lambda_\emptyset\ge0$ everywhere, $\orth\lambda_\emptyset\ge n-2$, $|\lambda_\emptyset(\emptyset)|=1$ and $\|\lambda_\emptyset\|_1=(n-3)2^{n-2}+2$.
\end{lemma}
\begin{proof}
Let $St$ be the set of the $n-1$ pairs at vertex $1$. Put $\lambda_\emptyset(y)=(-1)^{n-1+|y|}(|y|-1)$ for $y\subseteq St$ and $\lambda_\emptyset(y)=0$ otherwise. A graph $y\subseteq St$ with $j$ edges has $\iota(y)=n$ if $j=0$ and $\iota(y)=n-1-j$ if $j\ge1$. So $s(\emptyset)\lambda_\emptyset(\emptyset)=1$, $\lambda_\emptyset(y)=0$ if $j=1$, and $s(y)\lambda_\emptyset(y)=j-1>0$ if $j\ge2$. For $S\subseteq E$ with $|S|<n-2$: if $S\not\subseteq St$ then $\lambda_\emptyset\up(S)=0$; otherwise $\lambda_\emptyset\up(S)=(-1)^{n-1}\sum_{y\subseteq St}(-1)^{|y|}\chi_S(y)(|y|-1)$, the correlation of the parity of the $n-1$ coordinates in $St$ with a polynomial of degree at most $|S|+1<n-1$, which is $0$. Finally $\|\lambda_\emptyset\|_1=1+\sum_{j\ge2}\binom{n-1}j(j-1)=1+\big((n-1)2^{n-2}-(n-1)\big)-\big(2^{n-1}-n\big)=(n-3)2^{n-2}+2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:iso}]
Let $n\ge4$ and $d=\lceil n/2\rceil$.

\emph{Upper bound.} Let $S$ be a set of $d$ edges that covers all vertices (a perfect matching if $n$ is even; a matching of $d-2$ edges and a path with two edges if $n$ is odd). Every $x\supseteq S$ has $\iota(x)=0$, so $\ISO_n=0$ on a subcube that fixes $d$ coordinates, and $\dpm(\ISO_n,\gamma)\le d$ for every $0<\gamma\le1$ by Lemma~\ref{lem:cert}.

\emph{The dual polynomial.} For a bad graph $x\ne\emptyset$ let $\lambda_x$ be the function of Lemma~\ref{lem:local} (by Lemma~\ref{lem:good}(c), $x$ has an edge), and let $\lambda_\emptyset$ be the function of Lemma~\ref{lem:star}. Put
\[
\psi=\Phi_n+\sum_{x\ \mathrm{bad}}c_x\lambda_x,\qquad c_x=\frac{\max(0,\,1-s(x)\Phi_n(x))}{|\lambda_x(x)|}.
\]

\emph{Orthogonal content.} $\orth\Phi_n\ge d$ by Lemma~\ref{lem:cover}. A bad $x\ne\emptyset$ has at least $\iota(x)+1$ components, and $\iota(x)=n-k(x)\ge n-\lfloor n/2\rfloor=d$ by Lemma~\ref{lem:good}(c); so $\orth\lambda_x\ge c(x)-1\ge d$. And $\orth\lambda_\emptyset\ge n-2\ge d$ because $n\ge4$.

\emph{Sign.} Every $c_xs\lambda_x$ is nonnegative, so $s\psi\ge s\Phi_n$, which is at least $1$ at good graphs by Lemma~\ref{lem:good}(b). At a bad graph $y$, $s(y)\psi(y)\ge s(y)\Phi_n(y)+c_y|\lambda_y(y)|\ge1$. So $s\psi\ge1$ everywhere.

\emph{Norm.} Write $\kappa_x=\|\lambda_x\|_1/|\lambda_x(x)|$. Since $s\psi>0$ and $c_x|\lambda_x(x)|\le1+|\Phi_n(x)|$,
\[
\|\psi\|_1=\sum_ys(y)\psi(y)\le\|\Phi_n\|_1+\sum_{x\ \mathrm{bad}}(1+|\Phi_n(x)|)\,\kappa_x.
\]
For a fixed set of $k$ vertices there are at most $2^{\binom k2}$ graphs whose set of non-isolated vertices is that set, so by Lemma~\ref{lem:good}(a), $\|\Phi_n\|_1\le\sum_k\binom nk2^{\binom k2}2^{N-\binom k2}A_n=2^{N+n}A_n$. Let $x\ne\emptyset$ be bad with $k(x)=k$; then $2\le k$ and $2(n-k)>2^k$. By Lemma~\ref{lem:good}(a) and Lemma~\ref{lem:local}(iii), $(1+|\Phi_n(x)|)\kappa_x\le2^{N-\binom k2}(A_n+1)\,2^{n+|x|-2}$. The graphs $x$ with a given set of $k$ non-isolated vertices are subsets of the $\binom k2$ pairs inside that set, and $\sum_{x}2^{|x|}\le3^{\binom k2}$ over these subsets. So the bad graphs other than $\emptyset$ contribute at most
\[
(A_n+1)\,2^{N+n-2}\sum_{\substack{k\ge2\\2(n-k)>2^k}}\binom nk\Big(\frac32\Big)^{\binom k2}=(A_n+1)\,2^{N+n-2}(W_n-1).
\]
The empty graph contributes at most $(1+2^NA_n)\kappa_\emptyset\le2^N(A_n+1)\big((n-3)2^{n-2}+2\big)$. Written as $2^{N+n-2}(A_n+1)$ times a factor, the three contributions have the factors $4$ for $\Phi_n$ (as $2^{N+n}A_n\le2^{N+n-2}(A_n+1)\cdot4$), $W_n-1$ for the bad graphs other than $\emptyset$, and $(n-3)+2^{3-n}$ for the empty graph (as $2^N((n-3)2^{n-2}+2)=2^{N+n-2}((n-3)+2^{3-n})$). Altogether
\begin{align*}
\|\psi\|_1&\le2^{N+n-2}(A_n+1)\big(4+(W_n-1)+(n-3)+2^{3-n}\big)\\
&=2^{N+n-2}(A_n+1)\big(W_n+n+2^{3-n}\big)\le2^{N+n-1}(A_n+1)(W_n+n),
\end{align*}
the last step because $2^{3-n}\le W_n+n$. Hence $\gamma(\psi)\ge2^N/\|\psi\|_1\ge\gamma_n$, and Lemma~\ref{lem:dual} gives $\dpm(\ISO_n,\gamma)\ge d$ for $0\le\gamma\le\gamma_n$. With the upper bound this proves (a).

\emph{(b).} Let $\Lambda=\log_2n$. Since $\binom ni2^{-\binom i2}\le2^{i\Lambda-i(i-1)/2}/i!$ and $i\Lambda-i(i-1)/2\le(\Lambda+\frac12)^2/2$, we get $A_n\le e\,2^{(\Lambda+1/2)^2/2}$ and $\log_2(A_n+1)\le\Lambda^2/2+O(\Lambda)$. The sum in $W_n$ has $k<\Lambda+1$ in every term, hence fewer than $\Lambda$ terms, each at most $n^k(3/2)^{k^2/2}\le2^{\Lambda(\Lambda+1)+0.2925(\Lambda+1)^2}$, as $\frac12\log_2\frac32<0.2925$. So $\log_2(W_n+n)\le1.2925\,\Lambda^2+O(\Lambda)$, and $\log_2(1/\gamma_n)=n-1+\log_2(A_n+1)+\log_2(W_n+n)\le n+1.8\Lambda^2+O(\Lambda)$, as $\frac12+1.2925=1.7925<1.8$.
\end{proof}

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found and proved the theorems; separate Claude Opus 5.5 agents re-derived the proofs and recomputed small cases exactly; Claude Fable 5.2 wrote this note and re-derived the proofs while writing. An OpenAI model, through the Codex command-line tool, checked the proofs of the matroid witness and of earlier forms of Theorems~\ref{thm:comp} and~\ref{thm:iso}; the repairs it found are applied. These checks are not peer review.

\end{document}